\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.88in,bottom=.93in]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Equitable list coloring at maximum degree eight},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Equitable choosability and coloring algorithms}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\aaN}{\widetilde a}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\setm}{\smallsetminus}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\definecolor{ink}{HTML}{204650}
\definecolor{wash}{HTML}{EAF2F1}
\definecolor{amber}{HTML}{93551D}
\definecolor{sand}{HTML}{F7EDDD}
\title{\bfseries Equitable list coloring at maximum degree eight}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
 \and Peiwei Wu}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every finite simple graph of maximum degree at most eight admits a proper
coloring from arbitrary lists of size \(k\ge9\) in which no color occurs more
than \(\lceil |V(G)|/k\rceil\) times. The new case is \(k=9\). We use the
accessible-class forest of Kierstead and Kostochka. In one tight configuration,
two rooted subtrees contain at most three full classes between them. In another,
equality in a charge count forces every list on the inaccessible side to
contain all five colors used there. Deleting any one vertex on that side
leaves a graph equitably colorable in those five colors. This permits a
second count with a strict deficit. The exchanges yield a direct polynomial-time algorithm
for the prescribed lists.
\end{abstract}
\begin{center}\small
\end{center}

\section{Introduction}
A proper coloring from vertex lists can use many more colors than the size of a
single list. What one can control is the largest color class. Write \(n=|V(G)|\).
A \(k\)-list assignment \(L\) gives each vertex a set of \(k\) distinct names.
A proper \(L\)-coloring \(f\) chooses \(f(v)\in L(v)\) at each vertex and gives
distinct names to adjacent vertices. It is \emph{equitable} if every name occurs
at most \(s=\lceil n/k\rceil\) times. A graph is equitably \(k\)-choosable if this
is possible for every such assignment. For an ordinary equitable coloring in a
specified palette of \(k\) colors, the class sizes, counting unused colors, differ
by at most one.

Hajnal and Szemer\'edi proved the ordinary equitable coloring theorem for
\(k>\Delta(G)\) \cite{HS}. Kostochka, Pelsmajer and West conjectured its
list counterpart and proved it, in particular, for \(n\le 2k\) \cite{KPW}.
Pelsmajer \cite{P} and Wang and Lih \cite{WL} obtained the maximum-degree-three
case. Building on their exchange proof for ordinary coloring \cite{KK08},
Kierstead and Kostochka proved the list conjecture through maximum degree
seven \cite[Theorem 4(a)]{KK13}. For maximum degree eight their general
bound gives \(k\ge10\) at every order. Their nine-color result assumes
\(\omega(G)\le8\) and \(n\ge27\cdot8^8\) \cite[Theorem 4(b),(d)]{KK13}.

\begin{thm}\label{th:main}
Every finite simple graph of maximum degree at most eight is equitably
\(k\)-choosable for every \(k\ge9\).
\end{thm}
\begin{thm}\label{th:alg}
Given such a graph and its \(k\)-lists, a deterministic algorithm constructs an
equitable \(L\)-coloring in time polynomial in the input size.
\end{thm}

Theorem~\ref{th:main} settles the first degree left open by the general
bounded-degree result. For comparison, every planar graph with
\(\Delta(G)\le k\) is equitably \(k\)-choosable for \(k\ge9\)
\cite{KKXp}. Related three- and four-color results assume minimum degree at least two
and bounds on the edge counts of induced subgraphs \cite{KKXs}. For proportional choosability,
Grace and Mudrock give the bound \(\Delta(G)+\mathrm{col}(G)-1\) for graphs
with an edge \cite{GM}, where \(\mathrm{col}(G)\) is degeneracy plus one.
This bound is sixteen on an eight-regular graph.

For fixed \(r\), Kierstead and Kostochka's polynomial-time algorithm
takes a graph of maximum degree at most \(r\) with prescribed
\((r+1)\)-lists and finds an equitable coloring or certifies that none
exists \cite[Theorem 44]{KK13}. At \(r=8\), Theorem~\ref{th:main}
guarantees the coloring outcome. Their Theorem~40(b) already gives a
construction for \(k\ge10\) at this degree. Section~\ref{sec:algorithm}
proves Theorem~\ref{th:alg} directly by implementing our exchanges.

We use the accessible-class forest, solo-edge exchanges and discharging
scheme of Kierstead and Kostochka \cite[Sections 2--5]{KK13}, retaining
their numbering from Proposition~\ref{p:8} through Proposition~\ref{p:23}.
Two counts in Section~\ref{sec:eight} handle the tight configurations.
In the first, the subtrees of two nonterminal short roots contain
at most three full classes between them. In the second, the usual path exchange balances the inaccessible
side after deletion of a vertex in a class reachable from the overfull
class. Equality in the first count makes all five colors common to the
lists on that side, so \emph{any} vertex there can be deleted and the
remaining classes balanced. Lemma~\ref{l:9} needs only this deletion
property, and Lemma~\ref{l:empty} treats unused colors at a singleton.

\section{Capacity, paths and unused colors}\label{sec:setup}
\begin{prop}\label{p:small}
If \(k>\Delta(G)\) and \(n\le 2k\), an equitable \(L\)-coloring can be found in
polynomial time.
\end{prop}
\begin{proof}
The empty graph needs no colors. Use the ordinary Hajnal--Szemer\'edi theorem
\cite{HS}, constructively as in \cite{KKMS}, to partition the graph into \(k\)
independent parts of size at most \(s\le2\). Complete all edges between parts.
The resulting graph is of the type treated by Erd\H{o}s, Rubin and Taylor
\cite{ERT}. Here is the matching argument for this type.

Whenever the two lists in a remaining pair have a common name, color the pair
with that name, remove the pair, and delete its name from all remaining lists.
If \(d\) pairs have been removed, there are \(h=k-d\) parts left, counting empty
parts, and every remaining list has at least \(h\) names. At termination the
two lists of each remaining pair are disjoint. For a nonempty set \(X\) of
remaining vertices with \(|X|\le h\), one list already provides \(|X|\) names.
If \(|X|>h\), the set contains a pair and its two lists provide at least
\(2h\ge |X|\) names. These are Hall's inequalities. Starting at an unmatched
vertex of the vertex--name bipartite graph, search alternately along unused
and matched edges for a free name. If none is found, every reached name is
matched to a distinct reached vertex other than the start, and all neighbors
of the reached vertices have been reached. This violates the inequality just
proved. Augmenting at most \(n\) times therefore assigns distinct names to all
remaining vertices. Each used name is confined to one independent part of
size at most \(s\). Section~\ref{sec:algorithm} gives the ordinary coloring
subroutine as well.
\end{proof}

Fix a positive integer \(r\) and write \(k=r+1+g\) with \(g\) a nonnegative
integer. Suppose a graph of maximum degree at most \(r\) fails to be
equitably \(k\)-choosable. Choose such a graph \(G\) with as few edges as
possible and fix a \(k\)-list assignment \(L\) witnessing the failure.
By Proposition~\ref{p:small}, \(s\ge3\), and \(k(s-1)<n\le ks\).
We use \(r=8\) for the main theorem and retain \(r\) in the structural
estimates to examine two configurations at \(r=9\).

We call a nonempty class \emph{short}
if its size is less than \(s\), and \emph{full} if its size is \(s\).
A nearly equitable proper coloring has one class \(V^+\) of size \(s+1\) and
all other classes of size at most \(s\).
\begin{lem}\label{l:seed}
There is a nearly equitable proper \(L\)-coloring.
\end{lem}
\begin{proof}
In an edgeless graph assign vertices successively to listed names with room.
Saturating all \(k\) names of an uncolored vertex would require \(ks\ge n\)
vertices already colored. Thus \(G\) has an edge \(uv\). Color \(G-uv\)
equitably by minimality. Its endpoints must have the same color. On restoring
the edge, \(v\) has a listed name missed by its neighbors since \(k>r\).
Moving \(v\) there either finishes or creates exactly the stated excess.
\end{proof}

Identify a nonempty class with its color, always retaining the name when the
class changes. Write \(H\) for the digraph on the used names with an arc
\(X\to Y\), \(X\ne Y\), if some \(x\in X\) lists \(Y\) and has no neighbor in
\(Y\). Such an \(x\) is a \emph{witness}. Let \(\A_0\) be the family of short
classes, \(\A\) the classes reaching \(\A_0\) in \(H\) (length zero allowed),
and \(\B\) the other used names. Unions of the classes in script families
are denoted by the corresponding italic letters. In particular \(A\) and
\(B\) are vertex sets. Choose the nearly equitable coloring \(f\)
lexicographically to maximize first \(\abs{\A_0}\) and then \(\abs A\).
We call these choices (C0) and (C1), respectively.

\begin{lem}\label{l:rotate}
An excess can be transferred along a simple witnessed path to a class with room.
In particular \(V^+\in\B\).
\end{lem}
\begin{proof}
On the path \(X_0,\ldots,X_d\), shift one original witness of each arc to the
next class, starting at the last arc. A receiver loses at most one original
vertex before the incoming witness arrives, and each class receives at most
one vertex. Properness and list membership follow. Only the endpoint sizes
change. If the initial excess reaches a short class, this finishes the coloring.
\end{proof}

Let \(\B'\) be the used names reachable from \(V^+\), including \(V^+\) itself.
Then \(\B'\subseteq\B\). Put \(b=|\B|\), \(b'=|\B'|\), \(\aaN=k-b\), and
\(c=|\A\setm\A_0|\). The inequality \(bs+1\le n\le ks\) gives \(b<k\).
At the given order one has exactly
\begin{equation}\label{eq:sizes}
 |B|=bs+1,\qquad |B'|=b's+1,\qquad |A|=\aaN s-1-p,\quad p=ks-n\ge0 .
\end{equation}
The number of accessible names can exceed \(\aaN\). Adding \(p\) isolated
vertices with \(k\)-lists preserves the cap \(s\), so an equitable coloring
of the enlarged graph restricts to one of \(G\). In the nine-color cases
with \(b=5\), the value of \(p\) will tell us whether a singleton occurs.

Choose a spanning forest \(F\) of \(H[\A]\) directed toward the roots
\(\A_0\), for example by decreasing distance to that family. A full class \(W\)
has parent \(p(W)\) and a fixed witness \(p_W\in W\) for \(W\to p(W)\).
Write \(F[X]\) for \(X\) and its descendants and \(m(X)=|F[X]|\), in classes.
For \(Z\in\A\), let \(\M(Z)\) comprise all \(X\in\A\setm\{Z\}\) which
cannot reach any short class in \(H-Z\). We say that \(Z\) \emph{dominates}
these classes. A class \(Z\) is \emph{terminal} if \(\M(Z)=\varnothing\),
so every other accessible class still reaches a short class in \(H-Z\).
These paths may use arcs outside \(F\). Write \(\A'\) for the terminal classes, \(t=|\A\setm\A'|\), and
\(q=|\A_0\setm\A'|\).

\begin{lem}\label{l:dom}
A dominated class lies strictly below its dominator in \(F\). If
\(X\in\M(Z)\), then \(\M(X)\subseteq\M(Z)\setm\{X\}\). On the forest path
from \(X\) to \(Z\), every class before \(Z\) is dominated by \(Z\).
\end{lem}
\begin{proof}
The forest path from \(X\) to its root passes through \(Z\). An avoiding path
from any intervening class could be joined to its prefix, giving a walk from
\(X\) to a root avoiding \(Z\). From a walk one can delete cycles. Likewise
every path from a class dominated by \(X\) must first reach \(X\) and must
subsequently pass through \(Z\), unless it has already passed through \(Z\).
The forest path from \(Z\) avoids \(X\), so \(Z\notin\M(X)\).
\end{proof}

For \(y\in B\), an edge \(zy\) is \emph{solo} if \(Z=f(z)\in L(y)\cap\A\)
and \(N(y)\cap Z=\{z\}\). In the charge counts, \(y\) is the \emph{payer}
on this edge. Write \(S_z\subset B\) and \(S_y\subset A\) for
the sets of solo neighbors. For a family \(\D\) of names put
\(L_{\D}(v)=L(v)\cap\D\). Call \(y\in B\) \emph{deletable} if \(G[B-y]\)
has an \(L_{\B}\)-coloring with every class of size \(s\). Here and below
\(B-y=B\setm\{y\}\).

\begin{lem}[Unused colors]\label{l:empty}
A vertex in \(B\), or a vertex in an accessible class of size at least two,
lists no unused name. The same holds for any \(z\in A\) with a deletable
solo neighbor, including a vertex in a terminal singleton.
\end{lem}
\begin{proof}
Move the vertex to a listed unused name. From \(V^+\) this finishes.
From a full class it creates two nonempty short classes. From a short
class of size at least two it leaves that class short and creates a new
one. Both increases contradict (C0). For the last assertion, color \(B-y\)
in its own names, give \(z\) the unused name, and put \(y\) into \(f(z)\)
in place of \(z\). Its only neighbor there has left. The old sizes on \(A\)
are restored even if \(z\) was the only member of its class. Every class
now has size at most \(s\).
\end{proof}

\begin{prop}[Deletion]\label{p:8}
Every \(y\in B'\) is deletable. The restriction to \(B'-y\) can also be
balanced using just \(\B'\).
\end{prop}
\begin{proof}
Delete \(y\), then rotate along a simple \(V^+,f(y)\)-path. If \(y\in V^+\)
the path has length zero. Otherwise its terminal class has one free place
and no outgoing witness on this path. All other classes in \(\B\) retain
their size. The rotation is confined to \(\B'\).
\end{proof}

Every \(y\in B\) meets every class in \(L(y)\cap\A\), since an arc into
\(\A\) would make \(f(y)\) accessible. For \(y\in B'\) the same observation
applies to every listed class outside \(\B'\), by forward reachability.
Lemma~\ref{l:empty} therefore gives
\begin{align}
 |L(y)\cap\A|\ge\aaN,\quad d_A(y)\ge\aaN,\quad d_B(y)\le b-1-g
       &\qquad (y\in B),\label{eq:degB}\\
 d_{V(G)\setm B'}(y)\ge k-b',\quad d_{B'}(y)\le b'-1-g
       &\qquad (y\in B').\label{eq:degP}
\end{align}
We use \(d_D(v)=|N(v)\cap D|\) for vertex sets \(D\).

\section{Solo edges and the accessible forest}\label{sec:solo}
A solo edge offers a place for its endpoint \(y\in B\), provided its unique
blocker \(z\) can leave. Moving \(z\) along any available route is unsafe.
The route may lead back into the very class reserved for \(y\).
Figure~\ref{fig:forest} shows both this difficulty and the forest used to track
the returning witness.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.96cm,y=.94cm,>=stealth,thick,
 cls/.style={draw=ink,rounded corners=2pt,fill=white,minimum width=.76cm,
 minimum height=.48cm,inner sep=2pt},every node/.style={font=\small}]
\fill[wash,rounded corners] (0,0) rectangle (7.65,3.55);
\fill[sand,rounded corners] (7.9,0) rectangle (15.25,3.55);
\node[anchor=west,font=\bfseries\small,text=ink] at (.15,3.24) {The accessible forest};
\draw[ink,rounded corners] (.24,.32) rectangle (2.62,2.85);
\node[anchor=west] at (.36,2.60) {$\B$};
\draw[ink,dashed,rounded corners] (.42,.52) rectangle (2.43,2.24);
\node at (.79,2.00) {$\B'$};
\node[cls] (vp) at (1.01,1.55) {$V^+$};
\node[cls] (yy) at (1.86,.84) {$Y$};
\draw[->] (vp) -- (yy);
\node[cls] (u1) at (3.77,2.25) {$U_1$};
\node[cls] (u2) at (5.25,2.25) {$U_2$};
\node[cls] (t0) at (6.74,2.25) {$T_0$};
\node[cls] (w1) at (3.77,.85) {$W_1$};
\node[cls] (w2) at (5.25,.85) {$W_2$};
\draw[->,ink] (w1) -- node[right,font=\scriptsize] {$p_{W_1}$} (u1);
\draw[->,ink] (w2) -- node[right,font=\scriptsize] {$p_{W_2}$} (u2);
\draw[amber,densely dotted,very thick] (yy.east) -- node[above,pos=.68,font=\scriptsize] {solo} (w1.west);
\node[font=\scriptsize,align=center] at (6.74,1.41) {singleton\\root};
\node[anchor=west,font=\bfseries\small,text=amber] at (8.06,3.24) {Returning to the reserved class};
\node[cls] (s) at (10.92,1.65) {$S=\{z\}$};
\node[cls] (h) at (13.82,1.65) {$F_j$};
\node[cls] (y) at (8.77,1.65) {$y_i$};
\draw[amber,densely dotted,very thick] (y.east) -- node[above,font=\scriptsize] {solo} (s.west);
\draw[->,ink] (s.north east) to[bend left=22] node[above,font=\scriptsize] {$z$ can leave} (h.north west);
\draw[->,amber] (h.south west) to[bend left=22] node[below,font=\scriptsize] {choose \(w\)} (s.south east);
\node[align=center,font=\scriptsize] at (11.60,.48) {If \(w\sim y_i\), the two arrivals in \(S\) conflict.};
\end{tikzpicture}
\caption{The forest on the left has two nonterminal roots, as in the
nine-color cases with \(b=5\). The dotted solo edge misses \(p_{W_1}\).
In the separate example on the right, the returning witness \(w\) can
share \(S\) with \(y_i\) exactly when they are nonadjacent.}
\label{fig:forest}
\end{figure}

For example, take \(s=3\), four vertices \(y_0,\ldots,y_3\) of color \(R\),
seven triples \(F_1,\ldots,F_7\) numbered internally \(0,1,2\), and singletons
\(S=\{z\}\) and \(T\). Join each \(y_i\) to \(z\) and to member \(i\bmod3\)
of each triple. These are all the edges. Every vertex lists \(R,S,F_1,\ldots,F_7\)
except that the vertex in \(T\) lists \(T\) in place of \(S\). Only \(R\)
is inaccessible, so \(\aaN=8\) although nine classes are accessible.
The only short class a triple can reach is \(S\). After \(z\) moves to \(F_j\),
returning its member \(i\bmod3\) to \(S\) blocks \(y_i\). Either other member
can share \(S\) with \(y_i\), completing the coloring.

\begin{lem}[Movable solo vertices]\label{l:9}
Let \(zy\) be solo, \(z\in Z\), and suppose \(y\) is deletable. If \(z\)
can move to \(U\in\A\setm\{Z\}\), then \(U\in\M(Z)\). On each simple
\(U,\A_0\)-path, every witness of the arc entering \(Z\) is adjacent to
\(y\). In particular, some child \(W\) of \(Z\) belongs to \(\M(Z)\) and
\(yp_W\) is an edge.
\end{lem}
\begin{proof}
Balance \(B-y\), replace \(z\) in \(Z\) by \(y\), and leave \(z\) uncolored.
On the accessible side all sizes are unchanged. A path from \(U\) to a
short class avoiding \(Z\) would survive. Shift along it and insert \(z\)
in \(U\), completing the coloring. Thus every such path uses \(Z\).

Consider its suffix after \(Z\), if any. If \(z\) witnessed the outgoing arc
of \(Z\), shift on the suffix beginning at its successor and insert \(z\)
there. This too finishes. Hence the outgoing arc has a surviving witness.
If some witness entering \(Z\) misses \(y\), this arc also survives. The
whole path can then be used for \(z\) from \(U\), again finishing. Apply
this argument to the forest path and use Lemma~\ref{l:dom} for its entering
child.
\end{proof}

For \(y\in B'\) put \(\mathcal S_y=\{f(z):z\in S_y\}\), and let
\(\mathcal T_y\) be the accessible classes met by \(y\) outside
\(\mathcal S_y\). Each member of \(\mathcal T_y\) accounts for one neighbor
in excess of the \(k-b'\) required outside \(B'\). Indeed, it either is
unlisted or has a second neighbor. Hence
\begin{equation}\label{eq:TS}
 |\mathcal T_y|\le b'-1-g-d_{B'}(y),\qquad
 |S_y|\ge\aaN-b'+g+1+d_{B'}(y).
\end{equation}
Let \(\widehat{\mathcal T}_y\) consist of full accessible classes \(W\)
with \(W\in\M(p(W))\) and \(yp_W\in E(G)\). Each lies in \(\mathcal T_y\).
Indeed, if \(W\) were listed and \(p_W\) the only neighbor there, move
\(p_W\) along its forest arc, shift the suffix to a root, and insert \(y\)
into \(W\), using Proposition~\ref{p:8} on \(B-y\).
Call \(z\in S_y\) \emph{good for \(y\)} when \(f(z)\) is not the parent
of a member of \(\widehat{\mathcal T}_y\). A solo vertex in a terminal
class is good for every incident payer in \(B'\).

\begin{cor}\label{c:10}
If \(z\in Z\) is good for \(y\in B'\), then \(z\) meets every class in
\((L(z)\cap\A)\setm\{Z\}\) and \(d_B(z)\le b-g\).
\end{cor}
\begin{proof}
A missed listed class would give the child in Lemma~\ref{l:9} and exclude
goodness. Lemma~\ref{l:empty} gives \(|L(z)\cap\A|\ge k-b=\aaN\), so
\(d_A(z)\ge\aaN-1\). Subtract from \(r\).
\end{proof}
\begin{cor}\label{c:11}
Each accessible class contains at most \(s-1\) vertices with solo neighbors
in \(B'\). In a full class \(W\) its witness \(p_W\) has no deletable solo
neighbor.
\end{cor}
\begin{proof}
The parent of \(W\) reaches a root along \(F\) without using \(W\).
Apply Lemma~\ref{l:9} to the move of \(p_W\). A short class has at most
\(s-1\) members to begin with.
\end{proof}

\begin{prop}\label{p:12}
A vertex of a full accessible class meets each listed nonempty class of
size at most \(s-2\). Every member of \(\M(Z)\) is full. Every nonterminal
\(Z\) has size at least \(s-1\) and dominates a terminal full class.
\end{prop}
\begin{proof}
Moving from a full class to a nonempty class of size at most \(s-2\)
increases the number of short classes by one, contrary to (C0). A short
class already reaches itself after deletion of any other class. Thus every
dominated class is full. Follow a path from one of them to its first short
class. The last arc comes from a full accessible class and hence ends at a
class of size \(s-1\). The dominator lies on the path. Finally descend through
dominated classes while possible. Lemma~\ref{l:dom} gives strict descent
through finite sets, ending at a terminal class still dominated by \(Z\).
\end{proof}

\begin{lem}[Useful solo edges]\label{l:13}
Let \(zy\) and \(zy'\) be solo edges, where \(z\in Z\), \(y\in B\) and
\(y'\in B'\) are distinct payers with \(yy'\notin E(G)\). Some child
\(W\in\M(Z)\) of \(Z\) has every witness of \(W\to Z\) adjacent to \(y'\).
\end{lem}
\begin{proof}
Balance \(B-y'\) and replace \(z\) in \(Z\) by \(y'\), leaving \(z\) aside.
Suppose the claimed child does not exist. We show that every original
accessible name still reaches a short class in the accessible part.
Paths avoiding \(Z\) survive. For a class dominated by \(Z\), take its
forest path. Its arc entering \(Z\) comes from a dominated child by
Lemma~\ref{l:dom}, and our supposition supplies a witness missing \(y'\).
For \(Z\) itself use its forest path as well. If the outgoing arc from \(Z\)
on any of these paths were witnessed by \(z\), inserting \(z\) along the
suffix would finish as in Lemma~\ref{l:9}. Otherwise that arc survives too.

Now \(z\) has a free listed name since \(k>r\). A free unused name or a
free accessible name finishes, in the latter case by a path shift.
All remaining names belong to \(\B\) and have size \(s\). Insert \(z\) in
a free one. This yields a nearly equitable coloring with the same number
of short classes. All the old accessible names remain accessible with the
same total number of vertices. The vertex \(y\) still has a name in \(\B\)
and now misses the altered class \(Z\), because its sole old neighbor there
was \(z\) and it misses \(y'\). Its class becomes accessible, strictly
increasing \(|A|\), contrary to (C1).
\end{proof}

\begin{cor}\label{c:14}
If \(z\) is good for \(y'\in B'\), then \(y'\) is adjacent to every other
member of \(S_z\), and \(|S_z\cap B'|\le b'-g\). In particular \(S_z\cap B'\)
is a clique whenever \(f(z)\) is terminal.
\end{cor}
\begin{proof}
A nonneighbor would give the child of Lemma~\ref{l:13}, whose fixed witness
is adjacent to \(y'\). This contradicts goodness. Apply
\eqref{eq:degP} to \(y'\). In a terminal class the assertion holds for each
of its solo payers in \(B'\).
\end{proof}

\begin{prop}\label{p:15}
There are at least two nonempty short classes.
\end{prop}
\begin{proof}
We first record a bound independent of their number. By \eqref{eq:sizes}
and \eqref{eq:degB}, the number \(e(A,B)\) of edges across the cut satisfies
\(\aaN(bs+1)\le e(A,B)\le r|A|<r\aaN s\), giving \(b<r\).
If there is no full accessible class, a vertex in \(B\)
lists at least \(k-b\ge2\) accessible names, all short. Otherwise a forest
path from a full class ends at a short class of size \(s-1\) by
Proposition~\ref{p:12}. If it were the only short class, every used class
would have size at least two. Lemma~\ref{l:empty} would then exclude all
unused names from all lists. If there are \(h\) used names, the order is
\((h-2)s+(s-1)+(s+1)=hs\). Thus \(h\le k\), and each \(k\)-list is the
same palette of size \(k\). The ordinary equitable coloring theorem finishes.
\end{proof}
\begin{prop}\label{p:16}
One has \(b\le r-1\), \(\aaN\ge 2+g\), and \(c\le\aaN-2\).
\end{prop}
\begin{proof}
The first bound was proved above, and \(\aaN=k-b\). If \(c>0\), the last
arc of a forest path ends at an \((s-1)\)-class, and a second nonempty short
class exists by Proposition~\ref{p:15}. Hence \(cs+s\le |A|<\aaN s\).
For \(c=0\) the bound follows from \(\aaN\ge2\).
\end{proof}

For each nonterminal root \(U\), fix a dominated terminal full class.
Different roots have disjoint forest subtrees. Together with the \(t-q\)
nonterminal full classes these choices account for at least \(t\) of the
\(c\) full classes, so \(q\le t\le c\). The nonterminal classes comprise
\(t-q\) full classes and \(q\) roots of size \(s-1\). Subtracting their
vertices in \eqref{eq:sizes} gives
\begin{equation}\label{eq:terminalsize}
       |A'|=|A|-(t-q)s-q(s-1)=(\aaN-t)s+q-1-p .
\end{equation}

\begin{prop}\label{p:17}
If \(J\) is a maximal independent set of \(G[B']\), then
\[
     \sum_{y\in J}|S_y|\ \ge\ (\aaN-b'+g)|J|+b's+1 .
\]
\end{prop}
\begin{proof}
The closed neighborhoods in \(B'\) of vertices of \(J\) cover \(B'\).
Thus \(\sum_{y\in J}(1+d_{B'}(y))\ge b's+1\). Sum \eqref{eq:TS}.
\end{proof}
\begin{prop}\label{p:18}
The forward reachable palette satisfies
\[
                   b'>\aaN-t+g,\qquad 2b'\ge\aaN+2g+1 .
\]
\end{prop}
\begin{proof}
Extend the independent set \(V^+\) greedily to a maximal independent
set \(J\) of \(G[B']\). Each payer in \(J\) has at most \(t\) nonterminal
solo neighbors. If \(b'\le\aaN-t+g\), Proposition~\ref{p:17} gives at least
\[
     (\aaN-t+g-b')|J|+b's+1\ \ge\ s(\aaN-t+g)+1
\]
terminal solo incidences. The \(q\) distinct dominated terminal full classes
each contain a witness incapable of receiving such an incidence, by
Corollary~\ref{c:11}. By \eqref{eq:terminalsize} at most
\(s(\aaN-t)-1-p\) vertices can receive them. Each receives at most one
from the independent set by Corollary~\ref{c:14}, a contradiction.

For the second assertion discard from \(S_y\) the vertices which are not good
for \(y\). At most \(|\widehat{\mathcal T}_y|\le|\mathcal T_y|\) are discarded,
as each lost class is the parent of some marked child and contains a unique
solo neighbor of \(y\). By \eqref{eq:TS} and the neighborhood cover, the
total remaining is at least
\[
      (\aaN-2b'+2g)|J|+2b's+2 .
\]
If \(2b'\le\aaN+2g\), this is at least \(s(\aaN+2g)+2>|A|\).
Two independent payers would share a good solo vertex, again contradicting
Corollary~\ref{c:14}.
\end{proof}

\section{Discharging and the extra-color case}\label{sec:charge}
A vertex in \(B\) must meet each accessible color on its list. To count this
requirement without paying twice for a class with several neighbors, distribute
one unit equally among those neighbors. A vertex of \(B'\) has a deletion
certificate, which restricts the solo edges on which it can pay. We can
therefore count its requirement a second time.

Order the nonterminal roots \(U_1,\ldots,U_q\) by nonincreasing
\(m_j=m(U_j)\), breaking ties by a fixed order of the names. For \(j\ge2\),
\begin{equation}\label{eq:joint}
         2m_j\le m_1+m_j\le 2+c\le\aaN .
\end{equation}
For a family of recipient classes in \(\A\), each \(y\in B\) distributes
one unit to each listed recipient class, split equally among its neighbors
there, with a second such unit if \(y\in B'\). Use \(\ch\) for the
received charge, extended to sets by summation, and put \(\beta=b+b'\).
Each neighbor contributes at most one to a vertex \(z\), with the possible
exception of a solo payer from \(B'\). Consequently
\begin{equation}\label{eq:basecharge}
                  \ch(z)\le d_B(z)+|S_z\cap B'|.
\end{equation}

For a vertex in a dominated class, the subtree of its dominator gives
\begin{equation}\label{eq:domdegree}
             d_B(v)\le r-\aaN+m(Z)
             \qquad (X\in\M(Z),\ v\in X).
\end{equation}
Indeed, \(X\) is full by Proposition~\ref{p:12}, so \(v\) lists at least
\(\aaN\) accessible colors by Lemma~\ref{l:empty}. If \(v\) missed a listed
class \(T\in\A\setm F[Z]\), the arc \(X\to T\) followed by the forest
path from \(T\) to its root would avoid \(Z\). Thus \(v\) has a neighbor
in every such \(T\). At most \(m(Z)\) of its listed accessible classes lie
in \(F[Z]\), which proves \eqref{eq:domdegree}.

\begin{prop}\label{p:19}
Let \(x\in X\in\A'\). If \(x\) has a solo neighbor in \(B'\), then
\(\ch(x)\le\beta-2g\), including when \(X\) is a singleton.
If \(X\in\M(U_j)\) and \(S_x\cap B'=\varnothing\), then
\(\ch(x)\le r-\aaN+m_j\). For \(X\in\M(U_j)\cap\A'\) with \(j\ge2\),
\(\ch(X)<s(\beta-2g)-1\).
\end{prop}
\begin{proof}
A terminal solo vertex in the first case is good. Corollaries~\ref{c:10}
and~\ref{c:14} bound the two terms in \eqref{eq:basecharge} by \(b-g\)
and \(b'-g\), including for a singleton by Lemma~\ref{l:empty}. For
\(X\in\M(U_j)\) with \(S_x\cap B'=\varnothing\), \eqref{eq:basecharge}
and \eqref{eq:domdegree} give \(\ch(x)\le d_B(x)\le r-\aaN+m_j\).
For \(j\ge2\),
\[
  r-\aaN+m_j=b-1-g+m_j<\beta-2g-1
\]
by \eqref{eq:joint} and Proposition~\ref{p:18}. At least the witness \(p_X\)
is covered by this strict bound by Corollary~\ref{c:11}. All other vertices
are covered by one of the first two bounds. Sum over \(|X|=s\).
\end{proof}

\begin{prop}\label{p:20}
If \(r\le\beta\), there are at least two nonterminal \((s-1)\)-classes.
\end{prop}
\begin{proof}
If \(q\le1\), then \(0<|A'|\le(\aaN-t)s\) by \eqref{eq:terminalsize}.
Here \(\A'\ne\varnothing\) by Proposition~\ref{p:15} and finite descent.
Each \(y\in B\) pays on at least \(\aaN-t\) terminal names, so the total
charge there is at least
\((\aaN-t)(\beta s+2)>\beta|A'|\). But with a solo payer from \(B'\)
a terminal vertex receives at most \(\beta-2g\), and without one it
receives at most \(r\le\beta\). This is impossible.
\end{proof}

The nine-color argument continues in Section~\ref{sec:eight} using
Propositions~\ref{p:19} and~\ref{p:20}. For the \(g\ge1\) part of
Theorem~\ref{th:main} we also need to control the charge received by the
roots. Adjust \(F\) until no legal change of one parent decreases
the sum of the indegrees of \(U_2,\ldots,U_q\), with the roots reordered
after each change. Call this condition \((\mathrm D1')\). At each strict
improvement the integer decreases, so at most \(c\) changes suffice. For a
root \(U_j\) let \(D_j\) be its children belonging to \(\M(U_j)\), and
write \(h_j=|D_j|\). For a nonterminal root \(h_j\ge1\) by
Lemma~\ref{l:dom}. Keeping track of these particular children ensures that
the terminal classes used to pay for them are dominated by the same root.

\begin{lem}\label{l:21}
Assume \(r\le\beta\) and \(2\le j\le q\). For \(u\in U_j\) with
\(S_u\cap B'=\varnothing\) one has \(\ch(u)\le r\).
If \(\ch(u)>\beta-2g\), each \(y\in S_u\cap B'\) meets a witness
\(p_W\) for \(W\in D_j\) with \(d_B(p_W)\le b-g+m(W)\).
Moreover
\begin{equation}\label{eq:rootcap}
             \ch(U_j)\le(s-1)\beta+h_j(b-g)-1 .
\end{equation}
In particular the last bound holds with the full forest indegree in place
of \(h_j\).
\end{lem}
\begin{proof}
The first bound follows from \eqref{eq:basecharge}. If \(u\) can move
within \(\A\), Lemma~\ref{l:9} supplies the required child for each such
\(y\). Otherwise \(d_A(u)\ge\aaN-1\), using \(|U_j|=s-1\ge2\)
and Lemma~\ref{l:empty}. Thus \(d_B(u)\le b-g\). For
\(\ch(u)>\beta-2g\), \eqref{eq:basecharge} forces
\(|S_u\cap B'|>b'-g\). Each of these payers has a nonneighbor among the
others by \eqref{eq:degP}. Lemma~\ref{l:13} again supplies a child in
\(D_j\). Since \(W\) is dominated by \(U_j\), its witness cannot move
outside \(F[U_j]\) within \(\A\). Nor can it move into
\(F[U_j]\setm(F[W]\cup\{U_j\})\). Making that class its parent would
leave all root subtree sizes unchanged and decrease the selected indegree
sum by one. Thus at least \(\aaN-m(W)-1\) of its listed accessible
classes contain neighbors, giving the asserted bound on \(d_B(p_W)\).

For the total let \(I=\{u\in U_j:\ch(u)>\beta\}\).
If \(I\) is empty, \eqref{eq:rootcap} follows from \(h_j\ge1\) and
\(b-g\ge1\), the latter by Proposition~\ref{p:18}. Otherwise each \(u\in I\)
has a solo payer in \(B'\), since \(r\le\beta\). By Lemma~\ref{l:9} only
classes in \(F[U_j]\) can escape its required accessible neighbors, giving
\(d_B(u)\le r-\aaN+m_j\). Different members of \(I\) have disjoint sets
of solo payers. Assign each such payer in \(B'\) to one of its witness
neighbors just obtained. The total is at most
\[
       \sum_{W\in D_j}(b-g+m(W))\le h_j(b-g)+m_j-1 .
\]
Using \eqref{eq:basecharge}, subtract \((s-1)\beta\) from the root charge.
The result is at most
\[
       |I|(r-\beta-\aaN+m_j)+h_j(b-g)+m_j-1
       \ \le\ h_j(b-g)-1 ,
\]
because \(I\ne\varnothing\), \(r\le\beta\), and \(2m_j\le\aaN\).
\end{proof}

\begin{prop}\label{p:22}
If \(r\le b+b'\), then \(b>(2s+1)g\).
\end{prop}
\begin{proof}
By Proposition~\ref{p:20}, \(q\ge2\). Charge the family
\(\mathcal Q=\A'\cup\{U_2,\ldots,U_q\}\), and let
\(\ell=|\A\setm\mathcal Q|\). Its complement within \(\A\) has one
\((s-1)\)-class, \(U_1\), and \(\ell-1\) full classes. Therefore
\(0<|Q|=(\aaN-\ell)s-p\), for \(Q=\bigcup\mathcal Q\).
The charge to \(Q\) is at least
\((\aaN-\ell)(\beta s+2)>\beta|Q|\).

For each \(W\in D_j\), \(j\ge2\), choose \(X_W=W\) if it is terminal,
and otherwise choose a terminal class dominated by \(W\). It is full,
dominated by \(U_j\), and belongs to \(F[W]\). These choices are disjoint
for different children and roots. Group \(U_j\) with its \(h_j\) selected
terminal classes. All ungrouped vertices are terminal and have charge
at most \(\beta\), by Proposition~\ref{p:19} or \eqref{eq:basecharge}.
Some group thus receives more than \(\beta((s-1)+h_js)\).
By Lemma~\ref{l:21} and Proposition~\ref{p:19} its charge is less than
\[
     (s-1)\beta+h_j(b-g)+h_js(\beta-2g).
\]
Subtracting the group's baseline gives \(h_j(b-g-2gs)>0\).
\end{proof}

\begin{prop}\label{p:23}
If \(g\ge r/6-1\), then \(r\le b+b'\).
\end{prop}
\begin{proof}
If \(b'\ge3g+3\), then \(b+b'\ge2b'\ge6(g+1)\ge r\).
Otherwise \(b'\le3g+2\), and Proposition~\ref{p:18} gives
\[
      r=\aaN+b-g-1\le b+b'+(b'-3g-2)\le b+b' .
\]
\end{proof}
For \(r=8\) and \(g\ge1\), Propositions~\ref{p:16}, \ref{p:22}
and~\ref{p:23} now give \(7\ge b>(2s+1)g\ge7g\ge7\).
This recovers the already known \(k\ge10\) range at this degree.

\section{Nine colors}\label{sec:eight}
Take \(r=8\) and \(k=9\), so \(g=0\) and \(\aaN=9-b\). By
Propositions~\ref{p:16} and~\ref{p:18} the remaining parameters satisfy
\begin{equation}\label{eq:filter}
 1\le b'\le b\le7,\qquad
 2b'\ge\aaN+1,\qquad
 \aaN-b'+1\le t\le c\le\aaN-2 .
\end{equation}
In particular \(b'\ge3\). If \(\beta<8\), the only possibilities with
\(b'\ge3\) are \((3,3)\) and \((4,3)\), of which the former fails \(2b'\ge\aaN+1\).
If \(\beta\ge8\), two nonterminal roots and their distinct dominated full
classes use at least \(4s-2\) vertices. Since \(|A|\le\aaN s-1\) and
\(s\ge3\), \(\aaN\ge4\), so \(b\le5\). With \(b'\le b\) this leaves
\((4,4),(5,3),(5,4),(5,5)\). Figure~\ref{fig:regimes} shows the five pairs that pass these
necessary tests.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.52cm,every node/.style={font=\small}]
\node[anchor=west,font=\bfseries\small,text=ink] at (-.65,8.45) {Admissible pairs before the final count};
\foreach \x in {1,...,7} {
 \node at (\x,0) {\x};
 \foreach \y in {1,...,\x}
  {\fill[black!10,rounded corners=.8pt] (\x-.37,\y-.37) rectangle (\x+.37,\y+.37);}
}
\foreach \y in {1,...,7}{\node at (0,\y) {\y};}
\node at (-.65,4) {$b'$}; \node at (8,0) {$b$};
\foreach \x/\y/\letter in {4/3/I,4/4/II,5/3/IV,5/4/III,5/5/III}{
 \fill[ink,rounded corners=1pt] (\x-.40,\y-.41) rectangle (\x+.40,\y+.41);
 \node[text=white,font=\scriptsize] at (\x,\y) {\letter};}
\draw[black!30] (8.58,.6) -- (8.58,7.7);
\foreach \yy/\romanlabel/\desc in {
 6.7/I/{Independent solo payers},
 5.2/II/{Joint subtree bound},
 3.7/III/{Two full-class witnesses},
 2.2/IV/{Common five-color palette}}{
 \node[anchor=west,text=ink,font=\bfseries\small] at (9,\yy) {\romanlabel};
 \node[anchor=west] at (10.15,\yy) {\desc};}
\node[anchor=west,font=\scriptsize] at (9,.75) {Gray cells are excluded by the structural bounds.};
\end{tikzpicture}
\caption{The lower triangle contains \(1\le b'\le b\le7\). Cells with the
same numeral use the same final count. Type IV requires a second charge
only when every payer lists the whole inaccessible palette.}
\label{fig:regimes}
\end{figure}

\subsection*{The pair \((4,3)\). Counting distinct witness edges}
Here \(\aaN=5\) and \(b'=3\). The incidence count uses only these
values and \(g=0\), so we retain \(r\) in the inequality below.
Propositions~\ref{p:16} and~\ref{p:18} force \(c=t=3\).
Extend \(V^+\) to a maximal independent set \(J\) in \(B'\) and put
\(x=|J|-s\).
Proposition~\ref{p:17} gives at least \(2|J|+3s+1\) solo incidences.
At most \(5s-1-c\) vertices can receive them by \eqref{eq:sizes} and
Corollary~\ref{c:11}. For a recipient hit \(d\ge2\) times, count all \(d\)
incidences and let \(\mu\) denote their total over such recipients. Each is
useful in Lemma~\ref{l:13}, since \(J\) is independent. The excess over
one hit per occupied recipient is at least \(2x+5\).
Since \(d\le r\), a recipient hit \(d\ge2\) times contributes
\(d\ge r(d-1)/(r-1)\) incidences to \(\mu\).

For each counted \((z,y)\), choose one child \(W\in\M(f(z))\) given by
Lemma~\ref{l:13} for payer \(y\). Map the incidence to \(yp_W\).
This is an injection into graph edges. Equality of images first determines
the endpoint \(y\in B'\), since all witnesses lie in \(A\). It then
determines \(W=f(p_W)\), hence its unique parent \(Z=f(z)\), and finally
\(z\), the unique neighbor of \(y\) in \(Z\). Furthermore
\(W\in\widehat{\mathcal T}_y\subseteq\mathcal T_y\), so each \(y\) contributes
at most \(|\mathcal T_y|\) such edges. Summing \eqref{eq:TS} and using the
neighborhood cover of \(B'\) gives
\begin{equation}\label{eq:witness-incidence}
  \ceil{\frac{r(2x+5)}{r-1}}\ \le\ \mu\ \le\ 3x-1
  \qquad(\aaN=5,\ b'=3,\ g=0).
\end{equation}
Indeed the upper sum is at most \(3|J|-\sum_{y\in J}(1+d_{B'}(y))\).
At \(r=8\), cross-multiplication gives \(5x\ge47\), so \(x\ge10\) and
\(\mu\ge29\).
There are just three full-class witnesses, of total degree at most \(24\).
The injection exceeds that capacity by at least five edges.

\subsection*{The pair \((4,4)\). A joint bound for two subtrees}
Here \(\aaN=5\), \(c\le3\), and \(B'=B\). Three nonterminal roots would
use, with their dominated full classes, at least \(6s-3>5s-1\) vertices.
Hence \(q=2\) and \(2\le t\le3\). In this case
\[
             |A'|=(5-t)s+1-p,\qquad m_1+m_2\le 2+c\le5 .
\]
Each payer sends two units to each of at least \(5-t\) terminal names.
Every terminal vertex has cap eight. For one dominated terminal full
class \(W_j\) in each subtree, \(p_{W_j}\) has no solo neighbor in \(B\)
and has cap \(8-5+m_j=3+m_j\). The \emph{sum} of these two caps is at
most eleven, saving at least \(16-11=5\). Thus demand minus capacity is
at least
\[
    2(5-t)(4s+1)-\{8((5-t)s+1-p)-5\}
         =7-2t+8p\ge1 .
\]

\subsection*{The three cases with five inaccessible colors}
For \(b=5\) the remaining values of \(b'\) are \(3,4,5\). In all
three cases \(\aaN=4\) and \(\beta=5+b'\ge8\).
Proposition~\ref{p:20} and \(q\le t\le c\le2\) force \(q=t=c=2\).
Each nonterminal root \(U_j\) dominates a terminal full class \(W_j\).
The distinct classes \(W_1,W_2\) exhaust the full accessible classes.
Each is therefore the sole child of its root and \(m_1=m_2=2\). The four classes contain \(4s-2\)
vertices, while \(|A|=4s-1-p\). Thus \(p=0\) or \(1\).
For \(p=0\) the remaining vertex forms a terminal singleton \(T_0\).
For \(p=1\) the four classes exhaust \(A\). In either case
\(|A'|=2s+1-p\).

Every payer lists at least four accessible colors, hence at least two
terminal ones. A terminal vertex receives at most \(\beta\) by
Proposition~\ref{p:19} and \eqref{eq:basecharge}, even at \(T_0\).
The two witnesses \(p_{W_j}\) have no solo payer in \(B'\) by
Corollary~\ref{c:11}, so each receives at most \(d_B(p_{W_j})\le8-4+2=6\)
by \eqref{eq:domdegree}. Since \(|B|+|B'|=\beta s+2\), we have
\begin{equation}\label{eq:five-first}
  2(\beta s+2)\ \le\ \ch(A')\
       \le\ \beta(2s+1-p)-2(\beta-6).
\end{equation}

\paragraph{The pairs \((5,4)\) and \((5,5)\).}
Subtracting the upper bound in \eqref{eq:five-first} from the lower
gives \(\beta-8+\beta p\). For \(b'=4\) this difference is \(1+9p\), and
for \(b'=5\) it is \(2+10p\). Both pairs are excluded.

\paragraph{The pair \((5,3)\).}
With \(\beta=8\), \eqref{eq:five-first} becomes
\[
                16s+4\ \le\ \ch(A')\ \le\ 16s+4-8p .
\]
Hence \(p=0\) and both bounds hold with equality. If a vertex \(y\in B\)
omitted one of the five names of \(\B\), at least five of its nine listed
colors would be accessible, by Lemma~\ref{l:empty}. At least three would
then be terminal. This one payer would raise the lower bound by at least
one unit. We conclude that \(\B\subseteq L(y)\) for every \(y\in B\).

Equation~\eqref{eq:degB} gives \(\Delta(G[B])\le4\). For any prescribed
\(y\in B\), the graph \(G[B-y]\) has \(5s\) vertices. The ordinary
Hajnal--Szemer\'edi theorem \cite{HS} gives it an equitable coloring in the
five colors of \(\B\), each used exactly \(s\) times. Every remaining vertex
lists all five, so this coloring witnesses the deletability of \(y\).

Compute a second charge \(\ch_2\) on the original \(f\) and \(F\).
Every vertex of \(B\) now sends two units to each listed terminal class,
split equally among its neighbors there. A terminal vertex \(z\in Z\) with a solo payer \(y\) lists no unused
name by Lemma~\ref{l:empty}, even if \(Z=T_0\). Since \(y\) is deletable and
\(\M(Z)=\varnothing\), Lemma~\ref{l:9} forces \(z\) to meet each other
accessible class it lists. Thus \(d_A(z)\ge3\) and
\(\ch_2(z)\le2d_B(z)\le10\). At a vertex without a solo payer, each
neighbor sends at most one unit, so its charge is at most eight.
In particular, Corollary~\ref{c:11} and universal deletability exclude
all solo payers at \(p_{W_1}\) and \(p_{W_2}\). Each of these two
witnesses receives at most \(d_B(p_{W_j})\le6\).
Every payer still lists at least two terminal colors, and \(p=0\) gives
\(|A'|=2s+1\). We obtain
\[
      20s+4=4(5s+1)\ \le\ \ch_2(A')\
         \le\ 10(2s-1)+2\cdot6=20s+2 .
\]
This contradiction completes the proof of Theorem~\ref{th:main}.

\subsection*{Two configurations at maximum degree nine}
Suppose there is a counterexample with \(r=9\) and \(k=10\). Choose one
with as few edges as possible and fix a nearly equitable coloring satisfying
(C0) and (C1) as in Section~\ref{sec:setup}. The bound \eqref{eq:domdegree}
excludes the pair \((b,b')=(5,3)\) and a potential equality configuration
for \((b,b')=(5,4)\).

\paragraph{The pair \((5,3)\).}
We have \(\aaN=5\), \(g=0\) and \(c=t=3\) by
Propositions~\ref{p:16} and~\ref{p:18}. Use the independent set \(J\)
and the injection \((z,y)\mapsto yp_W\) from the proof of
\eqref{eq:witness-incidence}. That inequality now gives
\(8(3x-1)\ge9(2x+5)\). Thus \(6x\ge53\), \(x\ge9\), and \(\mu\ge26\).
For each image edge \(yp_W\), Lemma~\ref{l:13} shows that \(W\) is
dominated by its parent \(Z=f(z)\). All strict descendants of \(Z\) are full, so
\(m(Z)\le1+c=4\). Applying \eqref{eq:domdegree} to \(p_W\in W\) gives
\(d_B(p_W)\le9-5+4=8\). Every image edge joins one of at most three
full-class witnesses to \(B'\subseteq B\), whence \(\mu\le3\cdot8=24\),
a contradiction.

\paragraph{The equality configuration for \((5,4)\).}
Suppose \(q=2,\ t=3,\ p=0\), and \((m_1,m_2)=(3,2)\). Here
\(\aaN=5\) and \(\beta=9\). The two root subtrees contain three full
classes between them. As \(c\le\aaN-2=3\), these are all the full
accessible classes. Exactly \(t-q=1\) of them, say \(V\), is
nonterminal. By Proposition~\ref{p:12}, \(V\) dominates a terminal full
class \(W\), which lies strictly below \(V\) by Lemma~\ref{l:dom}.
The larger subtree is therefore the chain
\(W\to V\to U_1\), so \(m(V)=2\). The smaller subtree has one full
child \(X\), which its nonterminal root \(U_2\) must dominate.

Apply \eqref{eq:domdegree} at \(V\) for \(p_W\), and at \(U_2\) for
\(p_X\). Both witnesses have degree into \(B\) at most \(9-5+2=6\).
By Corollary~\ref{c:11} neither has a solo payer in \(B'\), so
\eqref{eq:basecharge} bounds each charge by six.

Every other terminal vertex has charge at most nine by
Proposition~\ref{p:19} and \eqref{eq:basecharge}. Each vertex of \(B\)
lists at least five accessible colors, of which at most three are
nonterminal. Hence the charge on \(A'\) is at least \(2(|B|+|B'|)\).
Since \(|A'|=2s+1\) by \eqref{eq:terminalsize}, this gives
\[
    18s+4=2(9s+2)\ \le\ \ch(A')\
            \le\ 9(2s-1)+2\cdot6=18s+3 ,
\]
excluding the configuration. The bound at \(V\), one class below \(U_1\),
saves the last unit of charge.

\section{Finding the coloring}\label{sec:algorithm}
Order the vertices and color names as in the input, and break ties by these
orders throughout. For \(s\le2\) use Proposition~\ref{p:small}. For \(s\ge3\)
start with the vertex set and no edges, using the greedy initialization in
Lemma~\ref{l:seed}. Insert edges one at a time. If an edge is monochromatic,
move an endpoint to a free listed class. A proper coloring with at most one
class of size \(s+1\) results. It remains to turn each genuine excess into
an equitable coloring before the next insertion. We describe the search
explicitly because an existence argument using globally maximal (C0),(C1)
would not by itself give an efficient initialization.

\subsection*{Repairing a nearly equitable list coloring}
Compute \(H,\A_0,\A\) by recording all witnesses and searching backwards
from the short classes. A path from \(V^+\) solves the instance immediately.
Also try a listed unused name at every vertex in a class of size at least
two. Such a move either finishes or increases (C0). After an increase,
rebuild the data and start again. Otherwise compute \(\B'\) by forward search.
For each \(Z\in\A\), repeat the backwards search with \(Z\) removed to get
\(\M(Z)\). Form a forest by shortest paths. For \(g\ge1\), test all changes of
one nonroot parent, excluding its own subtree, and decrease the integer in
\((\mathrm D1')\) as long as possible.

The following operation implements the solo-edge tests. Given \(zy\) and
a balanced coloring of \(B-y\), put \(y\) in the place of \(z\) and leave
\(z\) uncolored. Keep that coloring of \(B-y\) fixed. Rebuild reachability
on the old accessible names in this partial coloring. An unused name may
also serve as a destination with room. Try every listed name free for \(z\)
which reaches a class with room. Shift the path and insert \(z\) at its
start. All original class sizes in the accessible part were preserved by
the replacement, so this operation finishes. In a test that seeks growth,
if all old accessible names still reach a short class, one can also try a
free full name in \(\B\) for \(z\). Recompute reachability in the resulting
full coloring and accept it if it already has an augmenting path or makes
strict lexicographic progress.

\paragraph{Check 1.}
For every solo pair \(z,y'\) with \(y'\in B'\), obtain the balanced coloring
by Proposition~\ref{p:8}. Run the path and unused-name tests just described.
The proof of Lemma~\ref{l:9} gives an executable path whenever its asserted
restriction fails, including when the entering witness must be changed.
The search on the modified graph finds such a path. It also tests the last
assertion of Lemma~\ref{l:empty} for these payers.

\paragraph{Check 2.}
Search the arcs from full accessible classes to short classes of size at
most \(s-2\). Use any such move and restart with larger (C0). If fewer than
two short classes remain, the proof of Proposition~\ref{p:15} gives a common
palette at this point, and the ordinary subroutine finishes. The crossing-edge
bound used in that proof already follows from the preliminary unused-name
test and the absence of an augmenting path.

\paragraph{Check 3.}
For each pair of nonadjacent distinct solo neighbors \(y,y'\) of the same
\(z\), with \(y\in B\) and \(y'\in B'\), use the deletion of \(y'\) and run
the exchange with the growth test. If the conclusion of Lemma~\ref{l:13}
fails, its proof supplies a surviving path to a short class for each old
accessible name. After inserting \(z\), the class containing \(y\) also
becomes accessible. The number of short classes stays fixed and their
accessible union grows.
Accept the improved coloring and restart. Equivalently, a search may
include unused names as extra roots in the temporary graph, provided it
checks the true potential, using only nonempty roots, before accepting
a growth move.

\paragraph{The five-color deletion test.}
If the preceding tests have produced no change, the local conclusions
used in the degree-eight counts of Sections~\ref{sec:solo}--\ref{sec:eight}
hold. For \(g\ge1\) they already
give a contradiction. For \(g=0\) only \((5,3)\) with all five names of
\(\B\) in every list on \(B\) can reach this point. Enumerate terminal
solo pairs \(z,y\) with \(y\in B\). Color \(G[B-y]\) equitably in those
five names by the ordinary subroutine and run the path and unused-name
tests. For \(y\in B'\) the previous deletion can be reused. If every test
fails, Lemmas~\ref{l:empty} and~\ref{l:9} hold for these terminal pairs,
and the witnesses of \(W_1,W_2\) have no solo payer. The second charge then
gives \(20s+4\le20s+2\). Thus one of the tests returns a coloring.
No call to an equitable list-coloring oracle is needed.

Forward reachability alone cannot supply the last test. For example at
\(s=3\), take four vertices of color \(R\), three of color \(T\), and twenty
vertices in singleton classes \(D_0,\ldots,D_{19}\). Number the seven
vertices in the two larger classes \(i=0,\ldots,6\), with the \(R\)-vertices first.
Vertex \(i\) meets and lists \(D_{(8i+j)\bmod 20}\) for \(0\le j<8\) and
also lists its own name. These are all the edges. Singleton \(D_h\) lists
\(D_h,\ldots,D_{h+8}\) cyclically. Then \(\B=\{R,T\}\) and \(\B'=\{R\}\).
After deleting a member of \(T\), four vertices are forced to use \(R\)
in the restricted palette of capacity three. Each solo edge also lacks the
reverse name at its singleton endpoint. This is a nearly equitable state
on which the stronger, unconditional deletion rule would fail.

\subsection*{The ordinary subroutine}
For completeness we give a version of the terminal exchanges in the
algorithm of Kierstead, Kostochka, Mydlarz and Szemer\'edi \cite{KKMS}.
Recomputing the search after a move simplifies the implementation.
This description suffices both for the small-order partition and for the
ordinary colorings used in the two deletion arguments.

On a graph of maximum degree less than \(h\), use a fixed palette of \(h\)
names. Insert vertices in order, maintaining class sizes differing by at
most one. Place the new vertex in any class it misses, preferring a smallest
such class. For the new order \(j\), put \(d=\lceil j/h\rceil\). The only
case needing repair has one class of size \(d+1\) and all others of sizes
\(d,d-1\). The preceding order had balanced classes, so no class has size
less than \(d-1\). Whenever \(d\) increases the insertion is already
balanced. In the repair use the same accessibility definitions at capacity
\(d\), with all \(h\) names present and every class of size \(<d\), including
an empty one, allowed as a root. Use upper-case vertex sets and script
families locally as before, and write \(a=|\A|,\ b=|\B|\). A path from the
excess gives the required shift and preserves the lower bound \(d-1\).
Otherwise \(a+b=h,\ a\ge1,\ |B|=bd+1\), and every vertex in \(B\)
meets each of the \(a\) accessible classes.

First search for a solo edge \(zy\) at a terminal class \(Z\), with
\(z\) movable to another accessible name \(U\). Shift along a path from
\(U\) to a deficient class avoiding \(Z\), move \(z\) to \(U\), and
replace it by \(y\) in \(Z\). On \(B-y\) the maximum degree is at most
\(h-1-a=b-1\). Its current coloring in \(b\) names is balanced if \(y\)
was in the excess class, and otherwise has exactly one excess and one
deficit from size \(d\). Recursively repair this coloring of \(B-y\).
The two resulting palettes are disjoint and every final size is \(d\) or
\(d-1\). This recursive call finishes its parent call.

Suppose the first search fails. We show that there are at least \(b\)
terminal accessible classes. If their number \(a'\) is smaller than \(b\),
there is a terminal class \(W\) having fewer than \(b\) outgoing accessible
arcs. To see this, order the roots first and then append classes with an
arc to an earlier one. If there is a nonterminal class, take the last such
class \(U\) and a terminal class \(W\) dominated by it. This \(W\) occurs
later than \(U\) and cannot have an arc to a class earlier than \(U\).
There are at most \(a'\) later classes, giving at most \(a'\) targets
including \(U\) and excluding \(W\). If all classes are terminal the bound
on the outdegree follows from \(a=a'<b\).

Every vertex in \(W\) then meets at least \(a-b\) accessible classes and
has at most \(2b-1\) neighbors in \(B\). Let \(S\subseteq W\) consist of the
vertices with solo payers. Each member of \(S\) meets every other accessible
class by failure of the first search and has at most \(b\) neighbors in \(B\).
A payer missing \(S\) has at least two neighbors in \(W\setm S\).
It follows that
\[
          bd+1=|B|\le b|S|+\tfrac{2b-1}{2}|W\setm S|
                     \le b|W|\le bd ,
\]
a contradiction. Thus \(a'\ge b\).

Let \(b'\) denote the number of names reachable from the excess and
write \(B'\) for their union. For \(y\in B'\), let \(\sigma(y)\) count its
terminal solo neighbors. It meets every accessible class, every class in
\(\B\setm\B'\), and has an additional neighbor in each of the \(a'-\sigma(y)\)
terminal classes where its neighbor is not unique. Hence
\[
  h-1\ge a+(b-b')+d_{B'}(y)+a'-\sigma(y),\qquad
  \sigma(y)\ge a'-b'+1+d_{B'}(y).
\]
Extend the excess class to a maximal independent \(J\subseteq B'\).
The closed neighborhoods cover \(B'\), so
\(\sum_{y\in J}\sigma(y)\ge (a'-b')|J|+b'd+1>a'd\), using \(a'\ge b'\)
and \(|J|\ge d\). Some terminal vertex \(z\) therefore has two distinct
nonadjacent solo payers \(y_1,y_2\in B'\).

Balance \(B-y_1\) by a forward path and replace \(z\) in \(Z\) by \(y_1\).
The vertex \(z\) meets the other \(a-1\) accessible classes as well as
\(y_1\) now in \(Z\). Among the \(b=h-a\) names of \(B\) one is free for
\(z\), since it has degree at most \(h-1\). Inserting it there creates an
excess. All old accessible names still reach a deficit by terminality:
other classes have paths avoiding \(Z\), and an outgoing arc used by \(Z\)
has a witness other than \(z\), since \(z\) was immovable inside \(\A\).
The current class of \(y_2\) now also reaches \(Z\). Repeat with strictly
more accessible names. At most \(h\) such repetitions occur in a call.
The only recursive branch, the first search, makes a single final recursive
call with fewer names. Thus the depth is at most \(h\) and the total number
of search iterations per insertion is \(O(h^2)\). All operations are
enumerations of vertices, names, arcs and paths found by graph search.
This proves the ordinary subroutine and its polynomial running time.

\subsection*{Termination and implementation}
In the list procedure the pair \((|\A_0|,|A|)\) has at most
\((n+1)^2\) values. Each accepted restart strictly increases it or has an
immediate augmenting path. There are at most \(4n\) edge insertions.
The number of input names is at most \(nk\). For a fixed coloring, each
vertex and listed target yields at most one candidate witness. Graph
search, including all single-class deletions, takes polynomial time.
At most \(c\le n\) strict forest improvements are made, testing at most
\(n^2\) changes of parent each time. For a fixed graph there are at most
\(8n\) solo edges and at most \(28n\) unordered pairs at a common
recipient, with at most two choices of designated payer per pair.
Each check rebuilds a polynomial-size digraph or calls the polynomial
ordinary subroutine. The bounds are polynomial also for variable \(k\)
in the explicit input. Together with Proposition~\ref{p:small}, this
proves Theorem~\ref{th:alg}.

\paragraph{Implementation and formal proof.}
The \href{https://github.com/zxcipo753/equitable-9-choosability-d8/blob/main/scripts/verify_equitable_9choosable_d8.py}{Python implementation}
contains both algorithms. Its tests cover the
degree-eight counts and exchanges, including a five-color deletion outside
\(B'\) in which a singleton moves to an unused color. The archived
degree-nine calculations use the total-degree and root-subtree bounds.
The two exclusions in Section~\ref{sec:eight} use the local bound
\eqref{eq:domdegree}.

The theorem \nolinkurl{KPW8.kpw_delta_8} in the
\href{https://github.com/zxcipo753/equitable-9-choosability-d8/tree/main/lean}{Lean~4 formalization} proves
Theorem~\ref{th:main} for finite simple graphs with lists of size at least
\(k\). Choosing \(k\) entries at each vertex gives the equivalence with
the exact-size formulation. The repository records the standalone statement,
the Lean and Mathlib toolchain, and the kernel replays with
\nolinkurl{leanchecker} and \nolinkurl{nanoda_bin}. Two modules for the Hajnal--Szemer\'edi
prerequisite \cite{HS,KK08} are adapted from
\nolinkurl{google-deepmind/formal-papers}, commit \nolinkurl{b2c4f738},
under Apache-2.0. The running-time bound in Theorem~\ref{th:alg} is
proved in this section.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived this investigation of the degree-eight
case of the Kostochka--Pelsmajer--West conjecture, directed the proof
strategy, and take responsibility for the content of the paper. AI assistants (Codex and
Antigravity) contributed to proof exploration, verification scripting,
Lean~4 formalization, and manuscript drafting.


\begin{thebibliography}{11}
\setlength{\itemsep}{.24\baselineskip}
\setlength{\parskip}{0pt}
\bibitem{HS} A. Hajnal and E. Szemer\'edi, Proof of a conjecture of P. Erd\H{o}s,
in \emph{Combinatorial Theory and Its Applications}, Vol.~II
(P. Erd\H{o}s, A. R\'enyi and V. T. S\'os, eds.), Colloq. Math. Soc.
J\'anos Bolyai 4, North-Holland, Amsterdam, 1970, 601--623.
\bibitem{ERT} P. Erd\H{o}s, A. L. Rubin and H. Taylor,
\href{https://www.renyi.hu/~p_erdos/1980-07.pdf}{Choosability in graphs},
Proc. West Coast Conf. on Combinatorics, Graph Theory and Computing
(Arcata, CA, 1979), \emph{Congr. Numer.} \textbf{26} (1980), 125--157.
\bibitem{KPW} A. V. Kostochka, M. J. Pelsmajer and D. B. West,
\href{https://doi.org/10.1002/jgt.10137}{A list analogue of equitable coloring},
\emph{J. Graph Theory} \textbf{44} (2003), no.~3, 166--177.
\bibitem{P} M. J. Pelsmajer,
\href{https://doi.org/10.1002/jgt.20011}{Equitable list-coloring for graphs of maximum degree 3},
\emph{J. Graph Theory} \textbf{47} (2004), no.~1, 1--8.
\bibitem{WL} W.-F. Wang and K.-W. Lih,
\href{https://doi.org/10.11650/twjm/1500407716}{Equitable list coloring of graphs},
\emph{Taiwanese J. Math.} \textbf{8} (2004), no.~4, 747--759.
\bibitem{KK08} H. A. Kierstead and A. V. Kostochka,
\href{https://doi.org/10.1017/S0963548307008619}{A short proof of the
Hajnal--Szemer\'edi theorem on equitable colouring},
\emph{Combin. Probab. Comput.} \textbf{17} (2008), no.~2, 265--270.
\bibitem{KKMS} H. A. Kierstead, A. V. Kostochka, M. Mydlarz and E. Szemer\'edi,
\href{https://doi.org/10.1007/s00493-010-2483-5}{A fast algorithm for equitable coloring},
\emph{Combinatorica} \textbf{30} (2010), no.~2, 217--224.
\bibitem{KK13} H. A. Kierstead and A. V. Kostochka,
\href{https://doi.org/10.1002/jgt.21710}{Equitable list coloring of graphs with bounded degree},
\emph{J. Graph Theory} \textbf{74} (2013), no.~3, 309--334.
\bibitem{KKXp} H. A. Kierstead, A. V. Kostochka and Z. Xiang,
\href{https://doi.org/10.1002/jgt.23203}{Equitable list coloring of planar graphs with given maximum degree},
\emph{J. Graph Theory} \textbf{108} (2025), no.~4, 832--838.
\bibitem{KKXs} H. A. Kierstead, A. V. Kostochka and Z. Xiang,
\href{https://doi.org/10.1016/j.disc.2026.114981}{Equitable list coloring of sparse graphs},
\emph{Discrete Math.} \textbf{349} (2026), no.~5, Article~114981.
\bibitem{GM} K. Grace and J. A. Mudrock,
An upper bound on the proportional choice number of a graph,
\href{https://arxiv.org/abs/2611.24740}{arXiv:2611.24740} (2026).
\end{thebibliography}
\end{document}